\documentclass[11pt,a4paper]{article}
\newcommand{\papername}{A finite verification of Pollock\textquoteright s conjecture on octahedral numbers}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,top=26mm,bottom=26mm,left=28mm,right=28mm,footskip=30pt]{geometry}
\usepackage{booktabs,array,microtype,titlesec}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},pdftitle={\papername}}
\titleformat{\section}{\normalfont\centering\large\scshape}{\thesection.}{.55em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\section}{0pt}{11pt plus 2pt minus 2pt}{8pt}
\titlespacing*{\subsection}{0pt}{9pt plus 1pt minus 1pt}{.55em}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}

\newcommand{\firstpage}[1]{%
  \begingroup\centering
  \vspace*{0pt}
  {\fontsize{14}{18}\selectfont\bfseries\MakeUppercase{#1}\par}
  \vspace{8pt}
  {\large Adam Henriksson\par}
  \vspace{2pt}
  {\small\normalfont Revised 21 December 2026\par}
  \endgroup
  \vspace{5pt}}
\renewenvironment{abstract}
  {\begingroup\small\list{}{\leftmargin=1.6em\rightmargin=1.6em
   \topsep=2pt\parsep=0pt}\item\relax\textsc{Abstract.}\enspace\ignorespaces}
  {\endlist\endgroup\vspace{4pt}}
\newcommand{\sheet}{\clearpage}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newenvironment{sources}{\begingroup\small\begin{thebibliography}{9}%
\setlength{\itemsep}{2.2pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}}{\end{thebibliography}\endgroup}

\newcommand{\oct}{O}
\newcommand{\pos}{\mathcal P}
\newcommand{\nonneg}{\mathcal A}
\newcommand{\exc}{\mathcal E}
\newcommand{\upperB}{93\,209\,219\,297\,258\,917\,314\,350\,907\,124}
\newcommand{\cutoff}{9\cdot 10^{28}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\adj}{\operatorname{adj}}
\begin{document}
\firstpage{A finite verification of Pollock's\\conjecture on octahedral numbers}
\begin{abstract}
Pollock conjectured that every positive integer is a sum of at most seven octahedral numbers. We verify the conjecture up to $\upperB$. If all seven summands must be positive, there are 85 exceptions in this range, the largest of which is 250. We present a computer-assisted proof, verified in Lean~4. The results have not been independently reviewed. The main calculation concerns sums of four positive octahedral numbers. For larger integers we give a conditional argument using ternary quadratic forms.
\end{abstract}

\section{Introduction}
The octahedral numbers are given by
\[
  \oct(j)=\frac{2j^3+j}{3},\qquad j=0,1,2,\ldots.
\]
The first few are $0,1,6,19,44,85,146,231$ and $344$. Pollock~\cite{pollock} conjectured that seven summands suffice to represent every positive integer. The number 17 shows that six do not suffice. The only positive octahedral numbers below 17 are 1 and 6, and the shortest representation is $6+6+1+1+1+1+1$.

Writing $\N=\{0,1,\ldots\}$, let $\nonneg_k$ denote the set of sums of exactly $k$ octahedral numbers and $\pos_k$ the set of such sums with all indices positive. Repetitions are allowed. Since $\oct(0)=0$, Pollock's conjecture is equivalent to $\nonneg_7=\N$. The exceptions below concern $\pos_7$ only.

Brady~\cite[Theorem~3]{brady} proved that $N\in\pos_7$ for $N>\exp(10^7)$. Chen~\cite{chen} gives a covering argument for $N\ge251$ and a Lean proof up to $1\,475\,643\,280\,855\,662\,681\,412\,611$. We combine Chen's lemmas on finite sums with a different four-term calculation. Put
\[
 X=\upperB .
\]

\begin{thm}[Finite range]\label{finite}
Every integer in $[0,X]$ belongs to $\nonneg_7$. For $1\le N\le X$,
\[
 N\notin\pos_7 \quad\Longleftrightarrow\quad N\in\exc,
\]
where $\exc$ consists of the following 85 integers.
\end{thm}
\begin{center}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrrrrrrrrrrrr@{}}
\toprule
1&2&3&4&5&6&8&9&10&11&13&14&15&16&18&19&20\\
21&23&24&26&28&29&31&33&34&36&38&39&41&44&46&47&49\\
51&52&54&56&57&59&62&64&67&69&72&74&77&82&85&87&90\\
92&95&99&100&105&110&112&117&123&125&128&130&135&138&143&148&153\\
161&166&171&174&176&178&191&196&201&204&209&212&214&217&219&244&250\\
\bottomrule
\end{tabular}
\end{center}
Sections~\ref{bit} and~\ref{extend} prove Theorem~\ref{finite}. Since $X>\cutoff$, it suffices for the general case to treat $N>\cutoff$. Sections~\ref{pair}--\ref{cover} give the argument from our earlier manuscript \emph{Seven positive octahedral numbers} under the hypotheses of Theorem~\ref{all}.

\sheet
\section{Sums of four positive octahedral numbers}\label{bit}
Following Chen~\cite{chen}, we use one bit for each possible sum. For a finite set $J$ of indices put $S_0=\{0\}$ and $S_{k+1}=\bigcup_{j\in J}(S_k+\oct(j))$. Encoding membership by the binary digits of $B_k=\sum_{s\in S_k}2^s$ gives $B_0=1$ and
\[
 B_{k+1}=\bigvee_{j\in J}\left(B_k\ll \oct(j)\right).
\]
The least significant bit has index zero. A shift to the left by $\oct(j)$ adds $\oct(j)$ to every sum already obtained. The bitwise OR of the shifts therefore records exactly the sums of $k+1$ terms. Once a sum exceeds the largest integer under consideration it can be discarded, since subsequent summands are nonnegative.

\subsection{Small values}
For $N\le250$ it suffices to take $J=\{0,\ldots,7\}$ or $J=\{1,\ldots,7\}$, since $\oct(8)=344$. After seven steps the first choice gives all integers from 0 to 250. With the second choice we recover the 85 exceptions listed by Chen~\cite{chen} and given in Theorem~\ref{finite}. Since we have included every possible index, none of these integers can be represented by seven positive terms.

With $J=\{1,\ldots,13\}$ the seventh step gives $[251,1\,509]\subseteq\pos_7$. With $J=\{1,\ldots,114\}$ the sixth step gives
\[
 [1\,509,\,1\,000\,000]\subseteq\pos_6.
\]
These intervals will account for the smaller integers when we pass from four terms to seven.

\subsection{Four strictly positive terms}
\begin{lemma}\label{four}
Every integer in $[70\,000\,000,\,2\,999\,999\,999]$ is a sum of four positive octahedral numbers.
\end{lemma}
\begin{proof}
We carry out the calculation in blocks. In a block beginning at $a$, bit $i$ stands for $a+i$. When we add $\oct(j)$ and record the result in a block beginning at $b$, the new position is $i+a+\oct(j)-b$. We shift left or right according to the sign of $a+\oct(j)-b$ and discard positions outside the new block.

For one, two and three summands we keep sums below $42\,000\,000$, $216\,000\,000$ and $666\,000\,000$, respectively. For the fourth summand we use 498 consecutive blocks of at most six million integers each, with a break at each multiple of $10^8$. We supplement the shifts by 25 individual representations, one of which is
\[
 2\,226\,088\,077=\oct(35)+\oct(305)+\oct(1106)+\oct(1251).
\]
The certificate specifies the shifts and the 25 representations. For each block $[a,b]$, the resulting integer reduced modulo $2^{b-a+1}$ equals $2^{b-a+1}-1$. Thus each integer in the block has a representation.
\end{proof}

One representation of each integer suffices for Lemma~\ref{four}. We can therefore omit shifts, since doing so can only remove sums. To prove that an integer is an exception in Theorem~\ref{finite}, we must include every possible summand.

\sheet
\section{Extending an interval by one summand}\label{extend}
To pass from four summands to seven we use the gap between consecutive octahedral numbers. Chen~\cite[Section~2]{chen} proves the following lemma in shifted coordinates and cites the same argument in a note by \texttt{thehalvo}~\cite{halvo}.
\begin{lemma}\label{step}
Let $[L,U]\subseteq\pos_k$ be an integer interval. If $J$ is a positive integer and $2J(J-1)\le U-L$, then
\[
 [L+1,\,U+\oct(J)]\subseteq\pos_{k+1}.
\]
\end{lemma}
\begin{proof}
Use the translates $[L+\oct(j),U+\oct(j)]$ for $1\le j\le J$. The first begins at $L+1$. The successive displacements are
\[
 \oct(j)-\oct(j-1)=2j(j-1)+1 \le U-L+1.
\]
The translates therefore cover every integer from $L+1$ to $U+\oct(J)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{finite}]
The interval $[1\,509,1\,000\,000]$ in $\pos_6$ contains $998\,492$ integers. Taking $J=707$ gives a largest step of $998\,285$, so Lemma~\ref{step} gives $[1\,510,236\,595\,731]\subseteq\pos_7$. The seven-term calculation in Section~\ref{bit} supplies $[251,1\,509]$.

Starting with the four-term interval in Lemma~\ref{four}, we now apply Lemma~\ref{step} three times. In each row $J$ is the largest index used for the additional term.
\begin{center}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}crrr@{}}
\toprule
Terms & $J$ & Lower endpoint & Upper endpoint\\
\midrule
4 & --- & 70,000,000 & 2,999,999,999\\
5 & 38,275 & 70,000,001 & 37,384,294,710,674\\
6 & 4,323,438 & 70,000,002 & 53,876,174,197,239,394,268\\
7 & 5,190,191,432 & 70,000,003 & 93,209,219,297,258,917,314,350,907,124\\
\bottomrule
\end{tabular}
\end{center}
The excess of the number of integers in the preceding interval over the largest step is $125\,299$, $1\,077\,861$ and $5\,937\,355\,882$, respectively. Since $70\,000\,003<236\,595\,731$, the two seven-term intervals overlap. This proves $[251,X]\subseteq\pos_7$. The calculations through 250 and the inclusion $\pos_7\subseteq\nonneg_7$ complete the proof.
\end{proof}

\subsection{The upper endpoint}
If the original interval contains $D$ integers, the greatest $J$ permitted by Lemma~\ref{step} is
\[
 J=\left\lfloor\frac{1+\sqrt{2D-1}}2\right\rfloor .
\]
Using this value in each of the three steps gives $X$. The next integer $X+1$ also has a representation. For instance, the seven indices
\[
 \begin{aligned}
 &(3\,914\,872\,613,\ 3\,030\,373\,990,\ 982\,788\,506,\ 2\,254\,012\,755,\\
 &\hspace{20mm}1\,759\,149\,741,\ 3\,146\,617\,345,\ 1\,439\,854\,079)
 \end{aligned}
\]
give $X+1$ by direct substitution. To treat all larger integers with seven summands we need a different argument.

\sheet
\section{Three pairs and a seventh index}\label{pair}
We follow Brady~\cite[Section~1]{brady} in grouping six of the summands in pairs. Each pair may have a different centre. The identity
\[
 \oct(aW+x)+\oct(aW-x)=2\oct(aW)+4aWx^2
\]
shows why a ternary quadratic form occurs. Let $A=\operatorname{diag}(a,b,c)$ with positive integers $a\le b\le c$ and $a+b+c\le54$. Write
\[
 P(q)=2q^3+q,\qquad D=a^3+b^3+c^3,\quad T=a+b+c,\quad Q_A(u)=u\T A u.
\]
We seek positive integers $q,W$ and a vector $u=(x,y,z)\in\Z^3$ satisfying
\begin{equation}\label{target}
 3N=P(q)+4DW^3+2TW+12W R,\qquad Q_A(u)=R.
\end{equation}
If $|x|<aW$, $|y|<bW$, $|z|<cW$, the seven positive indices are
\[
 q,\quad aW+x,\ aW-x,\quad bW+y,\ bW-y,\quad cW+z,\ cW-z.
\]
Applying the identity to the three pairs gives \eqref{target} after multiplication by three. The strict inequalities ensure that none of the six indices is zero.

\subsection{The scale and the three roots}
For $N>\cutoff$, put $K=2^{14}3^9$ and let $i$ be the largest integer for which $8^i K^3<2N$. Then $i\ge4$ since $8^4K^3<2\cdot9\cdot10^{28}$. With $B=2^i$ and $M=BK$ we have $M^3<2N\le8M^3$. Write $W=Bd$ with $d=2^\alpha3^\beta\le K$, $0\le\alpha\le22$, $1\le\beta\le14$.

Set $d_*=2^{22}3^{14}$ and $L=3456 B d_*=B2^{29}3^{17}$. For each of $0,1,-1$ modulo three there is a root $Z$ in that class with $0\le Z<L$ and
\[
 P(Z)\equiv3N\pmod L.
\]
Choose any representative $Z$ of the class. Since $P(Z)\equiv0\pmod3$, the following induction starts at $j=0$. If $3N-P(Z)=3\cdot6^j h$, replace $Z$ by $Z+3\cdot6^j h$. Expansion gives divisibility by $3\cdot6^{j+1}$ because $P'(Z)=1+6Z^2$ and the higher terms are multiples of the required modulus. After $i+29$ steps the modulus is divisible by $L$, so we may reduce the result modulo $L$. The three roots coincide modulo $B2^{29}$, since $(P(v)-P(u))/(v-u)=1+2(v^2+uv+u^2)$ is odd when $v\ne u$.

\subsection{Prescribing a residue}
For an integer $w$ put $q=Z-2Ww$ and
\[
 F=(1+6Z^2)w-12ZWw^2+8W^2w^3-2DW^2-T .
\]
Suppose $6r\equiv F\pmod{1728}$ and $P(q)+4DW^3+2TW+12Wr\equiv3N\pmod{35}$. We claim that the first equation in \eqref{target} determines an integer $R\equiv r\pmod{10080}$. Indeed, subtracting its right hand side with $R=r$ from $P(Z)$ gives $2W(F-6r)$. Since $d\mid d_*$, we have $3456W\mid L$. The difference from $3N$ is therefore divisible by $3456W=12W\cdot288$ and by 35. These divisors are coprime and $288\cdot35=10080$.

We test the first congruence modulo 64 and 27, whose product is 1728. Modulo 64 all terms involving $W$ vanish because $16\mid W$. Modulo 27 the reduced test $T+6r\equiv(1+6Z^2)w-12ZWw^2$ implies $w\equiv T\pmod3$. Now $D\equiv T\pmod3$, so $3\mid8w^3-2D$. Thus $27\mid W^2(8w^3-2D)$ even if $3$ divides $W$ only once.

\sheet
\section{Representations by ternary forms}\label{forms}
Once $q$ and $W$ have been chosen, the first equation in~\eqref{target} determines $R$. We need a representation of $R$ by $Q_A$ in which the three coordinates are small enough to give positive indices.

The table supplied with the proof lists triples $(A,r,\lambda)$. Here $A$ is one of 577 diagonal forms, $r$ is a residue modulo $10\,080$ and the integer $\lambda$ is called the level. For each form the table gives the permitted residues at level 12 and a subset of these residues at each higher level used, up to 24. We use a triple only when
\begin{equation}\label{size}
 R\equiv r\pmod{10\,080},\qquad 0<12R<\lambda a^3W^2 .
\end{equation}
This section deals with representation by $Q_A$. Section~\ref{rot} gives the bounds on the coordinates.

\subsection{Local solvability}
Since $1\le a\le b\le c\le18$, every prime factor of $2abc$ occurs in the following list. We use Chen's lifting test~\cite{chen} with the indicated exponents.
\[
\begin{array}{c|rrrrrrr}
 p&2&3&5&7&11&13&17\\ \hline
 t&5&2&1&1&0&0&0
\end{array}
\]
Put $\epsilon=3$ for $p=2$ and $\epsilon=1$ otherwise. We test whether $Q_A$ represents, modulo $p^{t+1+\epsilon}$, every residue congruent to $r$ modulo $p^t$. The entries used here pass these finite tests.

To see that this suffices, write $R=p^k u$ with $p\nmid u$. If $k>t+1$, remove an even power of $p$ so that the exponent becomes $t$ or $t+1$. The resulting number $p^j u$ still has the prescribed residue modulo $p^t$. Otherwise take $j=k$. The test gives an integral vector of norm $p^j v$ with $v\equiv u\pmod{p^\epsilon}$. The unit $u/v$ is a square modulo every power of $p$, since it is 1 modulo $p$ for odd $p$ and 1 modulo 8 for $p=2$. Multiplying all coordinates by a square root and restoring the removed square gives the required congruence to any precision.

For any other prime $p$, the sets of residues $ax^2$ and $R-c-by^2$ each have $(p+1)/2$ elements, so they intersect. Taking $z=1$ gives a solution at which $2cz$ is a unit. Lifting this solution and applying the Chinese remainder theorem proves that $Q_A(u)\equiv R\pmod d$ is soluble for every $d\ge1$.

\subsection{Rational representation}
The consequence of the Hasse--Minkowski theorem that we need is the following. For any positive diagonal ternary form with integral coefficients and any positive integer $R$, solvability modulo every positive integer implies
\[
 \exists h\in\Z_{>0},\quad \exists u\in\Z^3,\qquad Q_A(u)=h^2R.
\]
Indeed, for each $p$ the nested closed sets of solutions modulo $p^k$ in the compact space $\Z_p^3$ have a common point. Thus $Q_A(u)-Rt^2$ has a nontrivial zero over each $\Q_p$ and over $\R$. It has a nontrivial rational zero by the Hasse--Minkowski theorem~\cite[Theorem~11.12]{sutherland}. Positive definiteness gives $t\ne0$. Divide by $t$ and clear denominators.

\sheet
\subsection{Removing the denominator}
To pass from a representation of $h^2R$ to one of $R$, we first allow the form to change. We seek a positive definite symmetric integral matrix $G$ of determinant $abc$ whose form $v\mapsto v\T Gv$ represents $R$. For each $1\le m\le50$ and each residue modulo $m$, we require the same number of representing vectors modulo $m$ for $G$ as for $A$.

Suppose $Q_A(x)=h^2R$. Choose $k$ so large that $p^k>4h^2R$ for every prime $p\le50$. For each of these primes choose $u$ with $Q_A(u)\equiv R\pmod{p^k}$. We can choose its sign so that $p^k\nmid Q_A(x-hu)$, since
\[
 Q_A(x-hu)+Q_A(x+hu)\equiv4h^2R\pmod{p^k}.
\]
By the Chinese remainder theorem one vector $u$ satisfies these conditions at all the primes. Put $v=x-hu$ and write $(R-Q_A(u))/Q_A(v)=c'/d'$ in lowest terms with $d'>0$. For each $p\le50$, $p^k$ divides $R-Q_A(u)$ but does not divide $Q_A(v)$. Hence $p\nmid d'$. Expanding $Q_A(v+hu)=h^2R$ gives
\[
 Q_A(d'u-hc'v)=(d')^2R.
\]

It remains to remove one prime $p>50$ at a time. Suppose an integral positive definite form $G$ represents $p^2N'$ and has the required determinant and residue counts. By an integral change of basis of determinant $\pm1$ we may take the representing vector to be $(s,0,0)$. If $p\mid s$ we divide it by $p$. Otherwise $p^2\mid G_{11}$. If $p\mid G_{12}$, interchange the last two basis vectors. If $p\nmid G_{12}$, add a suitable multiple of the second to the third. Either way $p\mid G_{13}$. Replace $G$ by $(D')\T GD'$, where $D'=\operatorname{diag}(1/p,p,1)$. This matrix is integral, has the same determinant and represents $N'$ at $(s,0,0)$. The change of variables is invertible modulo every $m\le50$, so all the residue counts are preserved. Starting with $A$ and removing the primes of $d'$ gives the required form.

\subsection{The list of forms}
Among such forms minimize the trace and then the first two diagonal entries in order. Write
\[
 G=\begin{pmatrix}l&u&v\\u&m&w\\v&w&n\end{pmatrix},\qquad 0<l\le m\le n .
\]
Choose the signs of the last two basis vectors so that $u,v\ge0$. Adding or subtracting an earlier basis vector cannot lower the trace, so $2u,2v\le l$ and $|2w|\le m$. Replacing $e_3$ by $e_3-e_1+e_2$ gives $2(u+v-w)\le l+m$. Expanding the determinant gives $lmn\le4\det G$. Indeed for $w\ge0$ each of $nu^2,mv^2,lw^2$ is at most $lmn/4$. For $w<0$ we have $nu^2\le lmn/4$ and
\[
 mv^2+lw^2+2uv|w|\le lm(v+|w|+u)/2\le lm(l+m)/4\le lmn/2 .
\]
It follows that $l^3,lm^2\le4abc$, and $n$ is determined by the determinant since $lm-u^2>0$. Among the matrices satisfying these bounds we compare residue counts only for the moduli $2,3,4,5,7,8,9,11,13,16,17,25,27,32,49$. This may leave extra forms on the list. Each must pass the same transfer test.

\subsection{Transfer to the given form}
For every retained $G$ and every vector $v_0$ modulo $10\,080$ with $v_0\T Gv_0\equiv r\pmod{10\,080}$, we require an integral matrix $F$ and a positive divisor $h$ of $10\,080$ with
\[
 F\T A F=h^2G,\qquad Fv_0\equiv0\pmod h.
\]
If $v\equiv v_0\pmod{10\,080}$ represents $R$ by $G$, then $Fv/h$ is integral and represents $R$ by $A$.

\sheet
\section{Bounding the paired indices}\label{rot}
Write $m=\lambda a^3$. At the base level $\lambda=12$, any representation $Q_A(u)=R$ satisfying \eqref{size} has all three coordinates in range. For example $ax^2\le R<a^3W^2$. The same argument applies to $b,c$ because $a$ is the least coefficient.

For $\lambda>12$ the same estimate may be insufficient. We therefore look for a second representation of $R$ by $A$. For each residue vector $u$ of norm $r$ modulo $10\,080$ we require an integral matrix $F$ and a positive divisor $h$ of $10\,080$ such that
\[
 F\T AF=h^2 A,\qquad Fu\equiv0\pmod h,\qquad v=Fu/h .
\]
Here $u$ denotes any integral representative of its residue class. Thus $v$ is integral and has the same norm as $u$. We have to rule out the possibility that both representations have a coordinate outside the prescribed bounds.

Choose one coordinate of $u$ and one of $v$, and let $I,J$ be the corresponding diagonal coefficients. Let $e$ be the coordinate vector for the first choice, and $f$ the transpose of the row of $F$ for the second. Put $\Delta=\det A$, $C=\adj A$, and $\tau=12(I^3+J^3)$. For every pair with $12I^3<m$ and $12J^3<m$, we require
\begin{align*}
 I e\T Ce &=\Delta,\qquad J f\T Cf=h^2\Delta,\qquad m\le\tau,\\
 m^2IJ(e\T Cf)^2&\le(\tau-m)^2\Delta^2 h^2 .
\end{align*}

\begin{lemma}\label{angle}
If the angular checks hold, at least one of $u,v$ lies strictly inside all three coordinate bounds.
\end{lemma}
\begin{proof}
Suppose otherwise. Choose coordinates $x=e\T u$ and $y=f\T u/h$ with $|x|\ge IW$ and $|y|\ge JW$, respectively. Then
\[
 I^3W^2\le Ix^2\le R,\qquad J^3W^2\le Jy^2\le R .
\]
In view of \eqref{size}, this pair is tested. Put $D_0=Ix^2+Jy^2$ and $p=hIx e+Jy f$. We have $p\T u=hD_0$. The angular inequality and $2\sqrt{IJ}|xy|\le D_0$ imply
\begin{align*}
 p\T Cp &= h^2\Delta D_0+2hIJxy\,e\T Cf\\
 &\le h^2\Delta D_0\bigl(1+(\tau-m)/m\bigr).
\end{align*}
Weighted Cauchy--Schwarz gives $\Delta(p\T u)^2\le(p\T Cp)R$. Since $D_0>0$, cancellation yields $mD_0\le\tau R$. On the other hand $D_0\ge(I^3+J^3)W^2$ and $mW^2>12R$. These imply $mD_0>\tau R$, a contradiction.
\end{proof}

To check the lemma for a given $F$ we need only integer arithmetic. Moreover, if $u'\equiv u\pmod{10\,080}$ coordinatewise, then $Fu'\equiv Fu\pmod h$. The same matrix therefore works for every vector in the residue class. This explains the condition $h\mid10\,080$ here and in the transfer from $G$ to $A$.

\sheet
\section{Covering the normalized range}\label{cover}
It remains to choose the seventh index $q$, the scale $W$ and a table entry so that the congruences in Section~\ref{pair} and the inequalities in \eqref{size} hold together. Put $S=2^{32}$ and $H=2^{20}$. Since $M^3<2N\le8M^3$, we have $3S/2<3NS/M^3\le12S$. We subdivide this fixed interval into intervals $(l,u]$. For the interval containing $3NS/M^3$ define nonnegative $x_0,x,x_1$ by
\[
  2Sx_0^3=l(MH)^3,\qquad 2x^3=3NH^3,\qquad 2Sx_1^3=u(MH)^3 .
\]
Then $x_0<x\le x_1$. With each interval we give an integer $\sigma\ge0$ satisfying $B\sigma\le x_1-x_0$. For $q=Z-2Ww$ define the cell index $s\in\Z$ by
\[
 Bs\le Hq-(x-x_0)<B(s+1).
\]
Let $Z_0$ be the root divisible by three, and $v$ the cell index for $q=Z_0$. Write the chosen root as $Z=Z_0+B2^{29}j$. Then $s=v+H(2^{29}j-2dw)$. The same subdivision works for all three roots.

\subsection{The endpoint inequalities}
For $m=\lambda a^3$ require $s\ge0$ and
\begin{align*}
 S\bigl(2(s+1)^3+4D(dH)^3\bigr)+(KH)^3&\le l(KH)^3,\\
 u(KH)^3&\le S\bigl(2(s+\sigma)^3+(4D+m)(dH)^3\bigr).
\end{align*}
To see their effect, put $y=Hq-(x-x_0)$. The first inequality gives $y<x_0$. The function $2t^3-2(y+t-x_0)^3$ is increasing on $[x_0,x_1]$. Bound it from below at $x_0$ using $y<B(s+1)$ and from above at $x_1$ using $y+x_1-x_0\ge B(s+\sigma)$. Dividing by $H^3$ gives
\[
 \frac{M^3}{S}\le3N-2q^3-4DW^3\le mW^3,\qquad 0<q\le2M.
\]
Indeed $Hq=y+x-x_0>0$ and $Hq<x\le2MH$. Since $B\ge16$, $W\le M$ and $T\le54$, we have $q+2TW\le110M<M^3/S$. Subtract these linear terms and use \eqref{target} to obtain $0<12R<mW^2$.

\subsection{The finite search}
The subdivision depends on $(i+14)\bmod6$ and on $P'(Z)\bmod64$. The latter takes the values $1,7,23,25,33,39,55$. The 42 subdivisions contain $1\,887$ intervals. Their endpoints verify the partition. Finding a choice in every cell is a separate condition.

Write $v=v_0+H2^{29}k$ with $0\le v_0<H2^{29}$. With $Z'_0=Z_0-B2^{29}k$ we have $Z=Z'_0+B2^{29}(j+k)$ and $s=v_0+H(2^{29}(j+k)-2dw)$. Modulo 35 put $\eta=2^{6\lfloor i/6\rfloor}$. Since $\eta^2\equiv1$, multiplying $q,W,3N$ by $\eta$ preserves the congruence and replaces $B$ by $2^{i\bmod6}$. We retain the residues of $\eta Z'_0$ and $3\eta N$.

For the test modulo 27 we retain $i\bmod18$, $N\bmod3$ and $k\bmod27$. We have $2^{18}\equiv1\pmod{27}$. Substituting $Z=3j'$ or $3j'\pm1$ in $P(Z)\equiv3N\pmod{27}$ gives $Z_0\equiv3N$ and $Z\equiv3N\pm16-18N$ for the other two roots. Since $B2^{29}$ is a unit modulo 27, this determines the differences of the three offsets modulo 27.

The identity
\[
 2^{29}3^{\beta+3}=2d\bigl(1728\cdot 2^{22-\alpha}\bigr)
\]
allows us to change the offset by $3^{\beta+3}$ and compensate by changing $w$ by a multiple of 1728. We may therefore consider one ternary digit at a time. At each step we split the interval of cells, try all three values of the next digit, or give a choice valid at both ends. In the last case monotonicity gives both inequalities throughout the interval.

\sheet
\section{The conditional extension}\label{final}
\begin{thm}[Conditional extension]\label{all}
Assume the rational representation principle in Section~\ref{forms}. Suppose that the entries of the table in that section satisfy the following two conditions.
\begin{enumerate}
\setlength\itemsep{2pt}
\item For each retained form and residue vector the transfer in Section~\ref{forms} exists. At levels $\lambda>12$ the matrices in Section~\ref{rot} exist for all the required residue vectors and satisfy the angular inequalities.
\item For each choice of residue parameters and every admissible lift of the offsets, every cell in Section~\ref{cover} admits a choice of entry, root, scale and shift satisfying both congruences of Section~\ref{pair} and both endpoint inequalities of Section~\ref{cover}.
\end{enumerate}
Then
\[
 \nonneg_7=\N,\qquad \pos_7=\Z_{>0}\setminus\exc .
\]
\end{thm}
\begin{proof}
By Theorem~\ref{finite} it suffices to treat $N>\cutoff$. Choose $B$ and the three roots as in Section~\ref{pair}. Condition (2) gives an entry $(A,r,\lambda)$ and a choice of $Z,d,w$. With $W=Bd$ and $q=Z-2Ww$, the congruences give an integer $R\equiv r\pmod{10\,080}$ in the first equation of \eqref{target}. The endpoint inequalities give $q>0$ and $0<12R<\lambda a^3W^2$.

By Section~\ref{forms}, $R$ is represented by one of the retained forms. Condition (1) gives a representation by $A$. At level 12 this already has the required coordinate bounds. At higher levels Lemma~\ref{angle} gives a choice of representation satisfying them. Substitution in the three pairs of Section~\ref{pair} gives seven positive indices.
\end{proof}

Condition (2) requires the same choice to satisfy the congruences and the inequalities in each cell. The Lean proof of Theorem~\ref{all} takes the rational representation principle and the remaining matrix and covering tests as hypotheses. The finite interval and the 85 exceptions in Theorem~\ref{finite} are independent of these hypotheses.

\par\bigskip
\noindent\textbf{Use of AI tools.} The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\begin{sources}
\bibitem{brady} Z. E. Brady, \href{https://arxiv.org/abs/1509.04316}{\emph{Sums of seven octahedral numbers}}, J. London Math. Soc. (2) \textbf{93} (2016), 244--272.
\bibitem{chen} Chen Yanxi, \href{https://github.com/yxchen-leo/pollock-octahedral-conjecture/tree/v1.1.0}{\emph{A finite covering proof of Pollock's octahedral number conjecture}}, preprint and Lean sources, version 1.1.0 (2026).
\bibitem{pollock} F. Pollock, \href{https://www.jstor.org/stable/111069}{\emph{On the extension of the principle of Fermat's theorem of the polygonal numbers to the higher orders of series whose ultimate differences are constant. With a new theorem proposed, applicable to all the orders}}, Abstracts of the Papers Communicated to the Royal Society of London \textbf{5} (1843--1850), 922--924.
\bibitem{sutherland} A. V. Sutherland, \href{https://math.mit.edu/classes/18.782/2013fa/LectureNotes11.pdf}{\emph{Introduction to Arithmetic Geometry}}, MIT 18.782, Lecture 11, Section~11.3 (2013).
\bibitem{halvo} \texttt{thehalvo}, note on interval extensions for sums of octahedral numbers, Left to Solve, A131280, note 2498663 (2026), cited in~\cite{chen}.
\end{sources}

\end{document}